\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,tikz,microtype,hyperref}
\definecolor{ink}{RGB}{22,42,74}
\definecolor{jade}{RGB}{0,103,104}
\definecolor{brick}{RGB}{161,66,34}
\hypersetup{colorlinks=true,urlcolor=jade,linkcolor=ink,citecolor=jade,pdftitle={Prescribing the Parry measures of finite-type approximations}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb N}
\newcommand{\MM}{\mathcal M}
\newcommand{\LL}{\mathcal L}
\newcommand{\HH}{\mathsf H}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\head}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\opn}{\mathrm{[}}
\newcommand{\cls}{\mathrm{]}}
\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\small\color{jade}SYMBOLIC DYNAMICS \quad / \quad RESEARCH NOTE\hfill 28 DECEMBER 2026}
\par\medskip\hrule\bigskip
{\LARGE\bfseries\color{ink}\noindent Prescribing the Parry measures\\[3pt] of finite-type approximations\par}
\bigskip
\noindent{\large requirebuzz}\par\medskip
\noindent\textbf{Abstract.}
Given countably many sequences in a metrizable Choquet simplex $K$, we
construct a single mixing zero-entropy subshift with invariant-measure
simplex $K$ and a conjugate presentation for each sequence. At every large
order $n$, the Parry measure of the canonical $n$-word approximation in that
presentation approaches the prescribed $n$th target in the weak star metric.
The realization respects a prescribed finite group action on $K$. All
presentations agree on a common subsystem supporting every invariant
probability. In particular the entire sequence can converge to an ergodic
measure moved to a mutually singular measure by a radius-one involution.
This gives a negative answer to Question 4.17 of Cyr, Kra and Petite.
A second construction preserves this behavior with dense periodic points.

\section{Statement}
All shifts below are two-sided and have finite alphabets. For a nonempty
subshift $U\subset A^{\ZZ}$ put
\[
 U^{[n]}=\{z\in A^{\ZZ}: z_{[i,i+n)}\in\LL_n(U)\ \text{for every }i\in\ZZ\}.
\]
When $U$ is topologically mixing, $U^{[n]}$ is a mixing shift of finite
type (SFT). Write $\pi_n(U)$ for its unique measure of maximal entropy,
viewed on the ambient full shift, and $\MM(U)$ for the shift-invariant
Borel probabilities on $U$. By a metrizable Choquet simplex we mean a
nonempty compact metrizable convex set in a locally convex space with a
unique representing probability on its extreme points for each point.
Affine actions are by homeomorphisms. Take any metric $D$ inducing the
weak star topology on ambient probabilities.

\begin{thm}\label{main}
Let a finite group $G$ act affinely on a metrizable Choquet simplex $K$.
Fix any array $x_{j,n}\in K$, $j,n\ge1$. There are a mixing subshift $X$
of zero topological entropy, an action of $G$ by letter permutations on $X$,
a closed invariant subsystem $Y\subset X$, and an equivariant affine
homeomorphism
\[
 \Theta:K\longrightarrow\MM(X)=\MM(Y).
\]
There are conjugacies $\Phi_j:X\to X_j$ with one-block inverses, all
mapping $Y$ identically to the same copy of $Y$, for which
\[
 \lim_{n\to\infty}D\big(\pi_n(X_j),\Theta(x_{j,n})\big)=0
 \quad(j\ge 1).
\]
The $X_j$ use one common finite alphabet. For a finite list of rows,
all $\Phi_j$ may have radius one.
\end{thm}
We identify measures on $Y$ with their images under the inclusion appending
a blank track. The array is specified before constructing $X$.

\begin{cor}\label{negative}
There is a mixing zero-entropy shift $U$ with a radius-one involution
$\varphi\in\Aut(U)$ such that $\pi_n(U)$ converges to an ergodic $\mu$
and $\varphi_*\mu$ is mutually singular with $\mu$.
The same holds at entropy $\log q$ for every integer $q\ge2$.
\end{cor}
\begin{proof}
Take the interval with reflection, a single row constant at one endpoint,
and the two constant configurations as $Y$ as allowed in Section~\ref{core}.
On $U=X_1$ take the conjugate of the reflection. Its radius is at most one
since the inverse presentation is one-block. The two endpoint measures
are distinct point masses. For the product with a full $q$-shift, canonical
approximations commute with products. Their maximizing laws are products
with the uniform Bernoulli law by uniqueness and additivity. The limit is
again ergodic and is carried by the corresponding single phase.
\end{proof}

\begin{cor}\label{compact}
Given countably many nonempty compact subsets $F_j\subset K$, the
accumulation sets of the full sequences can be made exactly $\Theta(F_j)$.
More generally the joint accumulation set can be prescribed as any
nonempty compact subset of $K^{\NN}$ under coordinatewise identification.
\end{cor}
\begin{proof}
Concatenate successive finite $1/r$-nets in the chosen compact metric
space, using a product metric in the joint assertion. Apply
Theorem~\ref{main}. Coordinatewise errors tending to zero give an error
tending to zero in a bounded summable product metric.
\end{proof}

\head{Context.}
In their definition of the SFT cover and Question 4.17,
Cyr, Kra and Petite \cite{ckp} ask whether every limit point for a mixing
shift is fixed by a given automorphism. Corollary~\ref{negative} answers
this even when there is only one limit point. Existence of a characteristic
probability on zero-entropy integer shifts \cite{ft} is entirely compatible
with the example. See \cite{stable} for positive results from stability
of covers. Realization of arbitrary simplices by low-complexity subshifts
is known in strong forms without the finite action, for instance \cite{cd}.
We give the equivariant construction needed here. The selection concerns
the specific approximants of a presentation with no varying potentials.

\head{The finite-type measures.}
Mixing of cylinders makes the graph on length $n-1$ words with edges the
$n$-words primitive. For $n=1$ use a single vertex. This graph presents
$U^{[n]}$ by overlapping words. If $\lambda$ and $v>0$ are the Perron
eigenvalue and a right eigenvector, give each edge from $a$ to $b$
probability $v_b/(\lambda v_a)$ given $a$. The unique stationary Markov
law has entropy $\log\lambda$. For any stationary law the conditional
entropy of an edge given its past is at most the mean negative log of these
probabilities, equal to $\log\lambda$ by stationarity. Equality forces
these probabilities given the whole past by the relative entropy inequality.
This proves uniqueness. Path counts have rate $\log\lambda$ by the
eigenvector bounds. Logs are natural.

\section{An equivariant system of polynomial complexity}\label{core}
For Corollary~\ref{negative} alone one may skip this section and use
$Y=\{0^{\ZZ},1^{\ZZ}\}$ with the letter exchange. Sections 3--6 work for
any polynomial-complexity subshift $Y$ with a letter action of $G$.

\begin{lem}\label{finite}
For any finite list $F$ of real continuous affine functions on $K$ and
$\epsilon>0$ there are equivariant continuous affine maps
$P:K\to\Delta(S)$ and $R:\Delta(S)\to K$ for a finite free $G$-set $S$
with $\|F(RP(x))-F(x)\|_\infty<\epsilon$ uniformly in $x$.
\end{lem}
\begin{proof}
Write $A$ for the Banach space of continuous affine functions, and
$F=(f_1,\ldots,f_b)$. First ignore $G$. We claim that $(1,F)$ lies in
the norm closure in $A^{b+1}$ of the cone of finite sums
$\sum_i p_i(1,F(z_i))$ for $p_i\in A$ nonnegative and $z_i\in K$.
Otherwise take a separating functional nonnegative on the cone and
strictly negative at $(1,F)$. Each component is represented on $A$ by
a signed measure $\lambda_i$ carried by the extreme points. Indeed extend
to $C(K)$, take the positive and negative parts of the Riesz measure, and
represent the barycenter of each normalized nonzero part by its extreme-point
measure. Moreover any such signed measure inducing a positive functional
on $A$ is nonnegative. A positive functional has a positive extreme-point
representative by the same argument using a norm-preserving extension
(its norm is its value at one). Uniqueness for signed representatives follows
by comparing positive measures of equal mass and barycenter.

For every $z\in K$ the signed measure $\lambda_0+\sum_{i=1}^b f_i(z)\lambda_i$
is consequently nonnegative. Take densities relative to
$\sum_{i=0}^b|\lambda_i|$. Using a countable dense set of $z$ and continuity,
the density inequality holds simultaneously for all $z$ off one null set.
At a point $u$ outside it take $z=u$ and integrate. This contradicts
strict separation. If the approximating sum has first coordinate within
$\eta$ of $1$, divide its coefficients by $1+\eta$ and put the remaining
weight on one point. The additional error tends to zero with $\eta$.

Apply the approximation to all translates of $F$. Replace $i$ by $(g,i)$,
its coefficient by $p_i(g^{-1}x)/|G|$ and its point by $gz_i$. The resulting
coefficient and barycenter maps are equivariant and satisfy the estimate.
Duplicate indices if needed to have at least two labels.
\end{proof}

\begin{prop}\label{base}
There is a subshift $Y$ with a letter action of $G$ and
$\MM(Y)$ equivariantly affinely homeomorphic to $K$. Its word count
can be taken $O(m\psi(m))$ for any given nondecreasing function
$\psi(m)\to\infty$.
\end{prop}
\begin{proof}
\emph{Finite levels.}
Use a metric on $K$ from a countable separating sequence of bounded
affine functions of norm at most one, weighted by $2^{-i}$. Such a sequence
exists by separability and separation. By Lemma~\ref{finite} choose
$(P_k,R_k,S_k)$ so $R_kP_k$ tends uniformly to the identity and
\[
 \sup_{x\in K}\|P_kR_{k+1}P_{k+1}(x)-P_k(x)\|_1\le 2^{-k}.
\]
At step $k+1$ include all coordinate functions of $P_k$ with sufficient
accuracy. Approximate $P_kR_{k+1}$ within $2^{-k}$ in column $\ell^1$
norm by a positive column-stochastic equivariant dyadic matrix $A_k$.
Round one column per orbit, after a tiny mixture with the uniform law,
and translate. The column labels form a free $G$-set. Denominators $m_k$
can be arbitrarily large powers of two with each integer entry of $m_k A_k$
as large as desired.

For $k<r$ put $A_{k,r}=A_k\cdots A_{r-1}$, and $A_{k,k}=I$.
The maps $F_k(x)=\lim_{r\to\infty}A_{k,r}P_r(x)$ exist uniformly by
$\ell^1$ contraction and summable successive errors. We have
$\sup_x\|F_k(x)-P_k(x)\|_1\le\sum_{r\ge k}2^{1-r}$.
They give a continuous equivariant affine injection into the inverse
limit since $R_kF_k$ converges uniformly to the identity (each $R_k$ is
$1$-Lipschitz for the chosen metric). Given a compatible point $z=(z_k)$,
take a cluster point $x$ of $R_r z_r$. For fixed $k<r$,
\[
 \|F_k(R_rz_r)-z_k\|_1
 \le \sup_y\|F_{r-1}(y)-P_{r-1}(y)\|_1+2^{-(r-1)}.
\]
Indeed project from level $r-1$ and compare $P_{r-1}R_r$ with $A_{r-1}$.
Thus $F_k(x)=z_k$ for all $k$.

\emph{Words and recognition.}
Start with distinct one-letter words $W_{1,s}=s$ on $S_1$. Put $N_1=1$
and $N_{k+1}=m_kN_k$. Each $W_{k+1,t}$ concatenates $m_k$ level-$k$ words
with multiplicities given by column $t$ of $m_kA_k$. For one representative
of each $G$-orbit of $t$, start with the same fixed label $s_0$ repeated
a different positive number of times for each orbit. Follow with one
copy of a different fixed label, then put the remaining copies in groups
by label. The counts allow this by our choice of denominators.
Translate to other columns by the action of $G$. The first label determines
the translating group element, and the first run length determines the orbit.
Thus all the words at a level are distinct and there are at most
$|S_k|+2$ runs of level-$k$ labels in each word.

Add a binary track. Require a phase $\alpha$ in the dyadic integers,
with track value $v_2(i-\alpha)\bmod 2$ at each integer $i\ne\alpha$.
At a possible exceptional integer allow either bit. Require a level-$k$
word on every block starting at $i\equiv\alpha\bmod N_k$ for every $k$.
These are closed joint conditions with the phase, and they are consistent
by nesting and compactness. Translation shifts the phase. If two phases
differ with valuation $a$, choose an integer at valuation $a+1$ from
the first. It has valuation $a$ from the second. Thus the track determines
the phase uniquely, and compactness makes each residue a continuous
function. The label at each block is now uniquely recognizable. Let $Y$
be the resulting subshift, with $G$ acting trivially on the binary track.

\emph{Measures.}
Under an invariant law the phase is uniform modulo each $N_k$.
Conditional on a block starting at zero, write $z_k$ for its label law.
A uniform origin in a level-$(k+1)$ block gives $z_k=A_kz_{k+1}$.
Conversely for any compatible vector take level-$r$ words with probabilities
$z_r$, repeat the chosen word in both directions and average the origin
uniformly modulo $N_r$. Use the matching dyadic track with the remaining
higher phase digits uniform. These laws are shift invariant: the phase
can equivalently be chosen uniformly in the dyadic integers, and the
word boundaries align with it modulo $N_r$. Their cluster points satisfy
all levels. At fixed $k\le r$ they have the required label probabilities
by the matrix product. These constraints pass to the limit in the joint
space with phases. Finally a length-$l$ observation is determined in
distribution by the level-$k$ label and uniform offset except at a boundary
or an undetermined phase symbol, of total probability at most $2l/N_k$.
This proves uniqueness. The correspondence is affine, continuous in the
forward direction by recognition, and equivariant, hence a homeomorphism.

\emph{Complexity.}
For $N_k\le m<N_{k+1}$ an $m$-word crosses at most one higher boundary.
Count words crossing such a boundary or a change of level-$k$ labels
by choosing two neighboring higher labels, a boundary or a change, and
its position in the window. This costs $O(m|S_k||S_{k+1}|^2)$ choices.
The offset modulo $N_{k+1}$ is then known, so at most one track bit is
undetermined. Without a change the lower label suffices together with the
phase modulo the smallest power of two at least $m$ and at most one
extra bit. This costs $O(m|S_k|)$. Since the sets $S_k$ can all be
chosen before rounding, arrange $\psi(N_k)\ge |S_k||S_{k+1}|^2$ for
$k\ge2$. This proves the bound.
\end{proof}

\section{Periodic words and finite islands}
Fix $Y$ as above of polynomial complexity, for instance with
$\psi(m)=m$. Denote the law corresponding to $x_{j,L}$ by $\nu_{j,L}$.
The following construction uses only the polynomial bound, the targets
and the letter action. We use periods $L\ge L_0$, where $L_0$ is a
sufficiently large absolute integer.

\subsection{The information in one period}
Put $d=\lfloor\sqrt L\rfloor$, $L=d^2+ad+r$, $0\le r<d$,
$0\le a\le2$. Split one period into $d$ cells numbered $i=0,\ldots,d-1$,
of lengths $d+a+{\bf1}_{i<r}$. A template also chooses
\[
 1\le h\le\lfloor\log_2 L\rfloor,\qquad g\in G.
\]
These are the row and the group element. The following data are kept
on separate finite tracks. Inactive entries are blank.

\begin{enumerate}
\item Mark the cell start, carrying $g,a$ and the length increment
$a+{\bf1}_{i<r}$. Mark offsets $r$ and $i$ from that start on two
separate tracks. On a third track put a tag $h$ sites \emph{before}
each start. This is a single unlabelled mark in the preceding cell.
From two successive starts and the intervening cell one reads $d,r,i,a,h,g$
and hence $L$ and the position modulo $L$. In particular no integer of
unbounded size is stored in a symbol.
\item On the base track put a chosen cyclic word $w_{h,L}$ of length $L$
whose subword on each cell is a word of $Y$. Apply $g$ to the word.
The choice approximates $\nu_{h,L}$ as specified below.
\item Put one binary digit on each start of index $0,3,\ldots,3(b_L-1)$,
where $b_L=\lfloor d/3\rfloor$. Choose the $b_L$ digits arbitrarily
and repeat them identically every period. Call these the repeated digits.
\item Independently in each period choose one of
\[
 T_L=\left\lfloor L^4\,2^{\sqrt L/3-b_L}\right\rfloor
 \quad\text{words of length}\quad t_L=\lceil\log_2 T_L\rceil
\]
over two symbols. For definiteness take the first $T_L$ words in lexicographic
order. Place their digits on a separate track at starts $0,\ldots,t_L-1$.
Only these adjustment words can vary from period to period.
\end{enumerate}
Here $t_L<d$ and the row tag lies strictly inside its cell for $L_0$
large. For finitely many rows we may instead put the row label directly
at each start and use every row at every period. Left multiplication on
$g$ and the letter action on the base track implement $G$.

\begin{lem}\label{empirical}
One can choose the words $w_{h,L}$ so that on every fixed cylinder their
cyclic frequencies differ from $\nu_{h,L}$ by $o(1)$, uniformly in
the available rows as $L\to\infty$.
\end{lem}
\begin{proof}
Sample the cells independently from the corresponding marginals of
$\nu_{h,L}$. For a fixed length $l$ the starts affected by boundaries
have fraction $O(l/d)$. The normalized count of occurrences within cells
has variance $O(1/d)$ since a cell contributes at most $(d+2)/L$.
This gives the assertion for any fixed finite family of cylinders by
Chebyshev's inequality. Increase the size of the family sufficiently
slowly, with tolerance tending to zero. The estimates are uniform in
the law and a separate word is chosen for each row.
\end{proof}

Set
\begin{equation}\label{rate}
 c=\frac{\log 2}{3},\qquad a_L=\frac{b_L\log 2+\log T_L}{L}
       =\frac{c}{\sqrt L}+\frac{4\log L}{L}+O(L^{-5}).
\end{equation}
Consequently $a_n-a_{n+1}\ge 2\delta_n$ for all sufficiently large $n$,
where $\delta_n=(c/10)n^{-3/2}$. This follows by differentiating the
two displayed main terms and bounding the two rounding errors separately.
The adjustment words avoid rounding the main entropy contribution to
a whole number of bits. The repeated digits themselves must allow all
binary tuples to accommodate every cut through a period.

\subsection{A mixing shift with no additional invariant laws}
An island is a nonempty contiguous part of a template of period $L$,
of length at most $3L$, enclosed by the special letters $\opn,\cls$.
These two letters are counted separately from its interior. Use
configurations with finitely many islands, separated by words of $Y$,
called guards. A guard between interiors of lengths $u,v$ has length at
least $\max(u^2,v^2)$. The two outer tails are one-sided restrictions
of points of $Y$. Allow also all of $Y$, and impose in every interval
of length $m$ the bound
\begin{equation}\label{sparse}
 \#\{\text{brackets}\}\le B(m)=10\lceil\log_2(m+1)\rceil .
\end{equation}
Take the closure and call it $X$. All extra tracks on $Y$ are blank.
Any single island of allowed length occurs by taking arbitrary outer
tails. Every finite word of $X$ already occurs before closure.

\begin{lem}\label{mix}
The shift $X$ is mixing and $\MM(X)=\MM(Y)$. In particular $X$ has zero
topological entropy.
\end{lem}
\begin{proof}
Take occurrences of two prescribed words in finite-island configurations.
Keep the entire island collections, with the prescribed origins separated
by any sufficiently large distance. In the gap insert a single one-letter
island with its brackets, using the facing tails up to that island on
both sides. The new finite guards are words of $Y$ and can be made
arbitrarily long. If one collection is empty use the corresponding
point of $Y$ up to the inserted island. Intervals meeting brackets from
two different collections, counting the inserted island as a collection,
are eventually so long that $B(m)$ dominates the fixed total bracket
count. This gives mixing at every sufficiently large separation.

The bracket density vanishes by \eqref{sparse}, so any invariant law
is supported on configurations without brackets. A length-$m$ word
without brackets comes from $Y$ or a single island of period $L\ge m/3$.
In the latter at most $O(1+\sqrt m)$ sites have marks or digits, and for
fixed $l$ at most $O(l(1+\sqrt m))$ starts of length-$l$ words cross
a cell boundary. Consequently by invariance almost surely there are
no marks and no forbidden base words. This gives the claimed equality
and zero entropy by the variational principle, or by the word estimates below.
\end{proof}

\section{What an approximation can see}
Fix a row $j$. The conjugacy $\Phi_j$ appends a track taking values blank,
zero or one. Immediately before a repeated digit at $s$, if $s-1$ and $s$
are in the same island, copy the digit to $s-1$ unless both of the following
conditions hold:
\begin{itemize}
\item the group label at $s$ is the identity,
\item the tag for row $j$ is seen at $s-j$, with no bracket or other start
in $[s-j,s)$.
\end{itemize}
Use blank elsewhere. This is a local rule: in the bracket-free pair
$s-1,s$ the presence of a repeated digit at $s$ is enough to make the
copy eligible. A missing tag gives no exemption. On a complete preceding
cell the tag condition tests exactly $h=j$. For a finite list of rows
test the row label at $s$ directly. In all cases the inverse just discards
the track. Write $U=\Phi_j(X)$ and fix $n$ sufficiently large depending on $j$.
Every word of length at most $n$ in $U^{[n]}$ has an actual witness in $U$.

\begin{center}
\begin{tikzpicture}[x=.8cm,y=.66cm]
 \draw[ink,thick] (0,0)--(12,0);
 \foreach \i in {0,...,12} {\draw[ink] (\i,-.09)--(\i,.09);}
 \draw[jade,very thick] (0,.52)--(0,.87)--(11,.87)--(11,.52);
 \node[jade,above] at (5.5,.87) {\small observed window of length $n$};
 \fill[ink] (0,0) circle (.115) (12,0) circle (.115);
 \fill[brick] (11,0) circle (.115);
 \draw[brick,thick,->] (12,.18) to[bend right=42] (11,.18);
 \node[below] at (0,-.15) {\small $s$};
 \node[below] at (12.3,-.15) {\small $s+n$};
 \node[brick,below] at (10.25,-.15) {\small $s+n-1$};
 \node[below,ink] at (5.5,-.76) {\small The copy, when present, reveals the next occurrence.};
\end{tikzpicture}
\end{center}

\begin{lem}\label{lower}
The entropy of $U^{[n]}$ is at least $a_n$.
\end{lem}
\begin{proof}
Take the template with $(L,h,g)=(n,j,e)$ and now allow every period to
choose its own repeated digits independently, as well as its own adjustment
word. The new track is blank. Any $n$ consecutive positions see exactly
one copy of each repeated digit position. Put those values into a single
tuple and repeat it. Adjustment words on the two sides of a cut were
already independently allowed. Realize the window in the middle of an
island of length $3n$, with the same starting phase and a full tag margin.
The new track is indeed blank there. Thus all these sequences lie in
$U^{[n]}$. Independent choices in successive periods give the asserted rate.
\end{proof}

\head{Recognition in bracket-free words.}
Call a template fast at order $n$ if $d\le n/20$.
A bracket-free word of length $n-1$ coming from a fast template
contains a complete cell and its next start, in fact many such pairs.
By construction any witness in $X$ must have the same period, row,
group label and phase. A guard has no such marks. Hence in a bracket-free
interval of length $l\ge n$ either every $n$-window is fast with consistent
data by overlap, or none is fast. Call the interval preferred if it is
fast with $(L,h,g)=(n,j,e)$. The same definition applies to individual
$n$-windows. In a fast interval the base letters are determined by the
data. The copy track is determined by the other tracks except within
a fixed distance depending on $j$ of the endpoints. This follows by
checking the local rule in windows of size at most $n$.

\begin{lem}\label{words}
The following are upper bounds on the log number of bracket-free
length-$l$ words in $U^{[n]}$, with constants uniform in $l,n$ for fixed $j$.
\begin{enumerate}
\item For $1\le l\le n$ the bound is $c\sqrt l+O(\log(l+2))$.
\item For $l\ge n$ the preferred words have bound $a_n l+O(\log n)$.
All other words have bound $(a_n-\delta_n)l+O(\log n)$.
\end{enumerate}
\end{lem}
\begin{proof}
For the first assertion use a witness in $U$. If $d>l$, there are at most
two cells meeting the word, so only boundedly many auxiliary symbols
and a bounded number of base words of $Y$. There are only polynomially
many possibilities. When $d\le l$ the parameters and starting phase cost
$O(\log(l+2))$ in log count, since $l/3\le L<(l+1)^2$.
At most four periods need be considered for adjustment words, also at
logarithmic cost. The number of independent repeated digits is at most
\[
 \min\{b_L,l/(3d)+O(1)\}\le \sqrt l/3+O(1).
\]
Indeed there is at most one such digit every three cells, including
across the join. This proves the first bound.

For $l\ge n$, if no window is fast, each $n$-window has polynomially
many possibilities because it meets a bounded number of cells or lies
in a guard. Cover by $\lceil l/n\rceil$ windows, allowing an overlap at
the end. The log count is $O((l/n+1)\log n)$, giving the desired bound.
For fast intervals the number of choices of parameters and phase is
polynomial in $n$, and $L\ge n/3$ by the length cap. We give the counts
with these parameters fixed.

\emph{Visible repetition.}
For $L<n$ every pair of corresponding digits at distance $L$ is seen in
a single window, so they agree. For $L=n$ outside the preferred case
consider any pair at $s,s+n$ in the interval. The copy at $s+n-1$ is
present and equals the second digit, as is checked by the local rule in
a window ending at $s+n$. The preceding cell and tag are available.
In a witness of the window $[s,s+n)$ this nonblank copy requires a digit
at the very next site in the same island. The witness has period parameter
$n$ by recognition, so this copy equals the first digit. This uses the
distinction between absence and a copied zero. Thus there are at most
$b_L$ independent repeated digits for these cases. The log count is at most
\[
 c\sqrt n+O((l/n+1)\log n).
\]
For $l=n$ the excess over $(a_n-\delta_n)n$ is $O(\log n)$, and the
slope of the error bound, $O((\log n)/n)$, is less than $a_n-\delta_n$.

\emph{Repetition possibly invisible.}
For $L=n$ preferred or $L>n$, allow arbitrary repeated digits. The number
of their positions is at most $lb_L/L+O(1)$. To see the uniform error,
remove full periods and note for $u<L$ that
$u/(3d)-ub_L/L=O(1)$, since $L=d^2+O(d)$. If $L\le2n$, the span of
each adjustment word is $O(\sqrt n\log n)<n$. Every complete adjustment
word is thus checked in one window. Allowing arbitrary bits in at most
two incomplete words costs $O(\log n)$. This gives the bound
$a_L l+O(\log n)$, sufficient by \eqref{rate}. If $L>2n$, allowing
all adjustment bits yields slope at most
$c/\sqrt L+O((\log L)/L)<a_n-\delta_n$ with $O(\log n)$ endpoint
cost since $L=O(n^2)$. This completes the count.
\end{proof}

\section{The entropy cost of inserting brackets}
The difficulty is to retain the gap $\delta_n$ when using the full
mixing approximation instead of an isolated template. We give a count
conditional on the arrangement of brackets.

Fix $m=\lfloor .45 n\rfloor$. In any word, a gap between consecutive
brackets has length $l$ excluding the brackets. Write its type as the
ordered pair of brackets. Immediately after $\cls$ and immediately before
$\opn$, up to $m$ sites without brackets form words of $Y$. This follows
from actual witnesses in $U$. Define a central interval in each gap as
follows.
\begin{center}
\begin{tabular}{lll}
\hline
Type & Guaranteed guard sites removed & Central length\\
\hline
$\opn\cls$ & none & $l$\\
$\cls\opn$, $l<2m$ & whole gap & $0$\\
$\cls\opn$, $l\ge2m$ & $m$ at each end & $l-2m$\\
$\opn\opn$ or $\cls\cls$ & $m$ on the guard side & $l-m$\\
\hline
\end{tabular}
\end{center}
In the second row there is a witness for the two brackets and everything
between. In the last row $l\ge n-1$ because actual consecutive brackets
alternate. Treat the bracket-free prefix and suffix as central intervals
without removing any sites. With no bracket take one central interval.
For a word $w$ let $r(w)$ be the number of brackets. Let $b(w)$ be the
total length of central intervals of length at least $n$ that are not
preferred.

\begin{prop}\label{count}
There is $\kappa>0$ such that for all sufficiently large $n$ the following
holds. Fix the bracket positions and types in a length-$N$ word and the
preferred or nonpreferred status of each long central interval.
The log number of words with these data is at most
\begin{equation}\label{charged}
 a_n N-\delta_n b(w)-P_n r(w)+C_n,\qquad
 P_n=\kappa\sqrt n/\log n ,
\end{equation}
where $C_n$ may depend on $j,n$ but not on $N$.
\end{prop}
\begin{proof}
Count the portions independently. The prefix and suffix satisfy
Lemma~\ref{words} up to a fixed cost depending on $n$. Each removed
guard piece costs $O(\log n)$ in log count. Relative to the allowance
$a_n$ per site and after subtracting $\delta_n$ for the specified
nonpreferred lengths, a long central interval costs $O(\log n)$ extra.
A short central interval of length $u<n$ costs at most
\[
 c(\sqrt u-u/\sqrt n)+O(\log n)
 \le c\sqrt n/4+O(\log n).
\]
For $u<\lceil\sqrt n\rceil$ this is only $O(n^{1/4}+\log n)$.

Ignore a uniform $O(n^{1/4}+\log n)$ per gap until the end.
A $\cls\opn$ gap of length at least $2m$ saves at least
$.64c\sqrt n$ since $2m/n-1/4>.64$ for large $n$. A same-type gap
saves at least $.19c\sqrt n$. A shorter $\cls\opn$ saves at least
$cl/\sqrt n$ before the ignored error.

Each $\opn\cls$ gap of length at least $\lceil\sqrt n\rceil$ has, on
either side where another gap exists, an adjacent gap of length at least
$2m$. Indeed a shorter one would have to be of type $\cls\opn$.
Its two brackets and the nearest $\lceil\sqrt n\rceil$ interior sites
of the island fit in a word of length at most
$2m+\lceil\sqrt n\rceil+3\le n$. In a witness the required guard length
is at least $n$, a contradiction. Transfer half the possible
$c\sqrt n/4$ cost of the island to each adjacent gap, charging missing
neighbors to $C_n$. A long $\cls\opn$ can receive two charges and a
same-type gap at most one. All such saving gaps therefore retain at least
$.06c\sqrt n$. This accounting is done across the whole word first.

Now split consecutive complete gaps into groups of $B(n)+1$,
with a final remainder. Every full group has total gap length at least
$n-O(B(n))$ by \eqref{sparse} on $n$-windows. If there is any long
$\cls\opn$ or same-type gap, its retained saving suffices. Otherwise all
$\opn\cls$ gaps of the group are shorter than $\lceil\sqrt n\rceil$,
since even at an end of the group one neighbor lies in the group.
They use $O(\sqrt n\log n)$ sites. The short $\cls\opn$ gaps together
then use at least $n/2$ sites. In either case the saving is bounded below
by a positive constant times $\sqrt n$. The ignored errors total
$O((n^{1/4}+\log n)\log n)=o(\sqrt n)$ per group. The final remainder
and the two ends have cost bounded solely in terms of $j,n$.
This proves \eqref{charged}.
\end{proof}

\section{Selection of the prescribed measures}
Let $\pi=\pi_n(U)$ and $W$ be its length-$N$ observation. Write
$\rho=\pi\{z_0\text{ is a bracket}\}$. The entropy of the bracket
indicator vector is at most $N H_2(\rho)$ with $H_2$ binary entropy
in nats. Given this vector, labels of brackets and central interval
statuses cost at most $(2r(W)+1)\log 2$ in conditional log count.
By Proposition~\ref{count}, subadditivity and Lemma~\ref{lower},
\[
\begin{split}
 a_n\le h(\pi)\le \HH(W)/N
 &\le a_n+H_2(\rho)+(2\log 2-P_n)\rho\\
 &\quad-\delta_n\,\mathbb E b(W)/N+(C_n+\log 2)/N .
\end{split}
\]
The maximum of $H_2(t)-ut$ on $[0,1]$ is $\log(1+e^{-u})$.
Absorb $2\log 2$ and use half of $P_n$ to obtain
\begin{equation}\label{rare}
 \frac{P_n}2\rho+\delta_n\limsup_{N\to\infty}\frac{\mathbb E b(W)}N
 \le \log(1+4e^{-P_n/2}).
\end{equation}
In particular $n\rho\to0$ and the second density without its coefficient
also tends to zero. The same estimate gives
\[
 0\le h(U^{[n]})-a_n\le \log(1+4e^{-P_n/2}).
\]
Here entropy $h$ of an SFT equals the entropy of its Parry measure.
This also proves zero entropy of $X$ by inclusion and conjugacy.

Every $n$-window lying in a preferred central interval is preferred by
recognition. Starts not accounted for this way number at most
$b(W)+O(n(r(W)+1))$, allowing removed pieces, short intervals and
end effects. Divide by $N$, take expectations, let $N\to\infty$ and use
stationarity. By \eqref{rare},
\[
 \pi_n(U)\{z_{[0,n)}\text{ is preferred}\}\longrightarrow 1.
\]
On that event the base letters are a cyclic rotation of $w_{j,n}$.
Only $O(\sqrt n)$ sites have nonblank additional entries, uniformly in
the phase. The within-window frequencies of any fixed length-$l$ cylinder
thus differ from $\nu_{j,n}$ by $o(1)$ by Lemma~\ref{empirical}, including
the $O(l/n)$ error of the cut. The expectation of the frequency over the
$n-l+1$ internal starts is precisely the cylinder probability under
$\pi_n(U)$. This proves convergence of the difference on every fixed
cylinder, hence the metric assertion by compactness. Lemma~\ref{mix}
and Proposition~\ref{base} give the remaining assertions of
Theorem~\ref{main}.

\head{Additional consequences.}
The entropy excess is asymptotic to $c/\sqrt n$ at every large order,
independently of the targets. In particular the entropy drops strictly
from $n$ to $n+1$ eventually by \eqref{rate} and \eqref{rare}. The
constructed presentations therefore have no eventual plateaux.
For a single nonconvergent example take the two-point base and alternate
the two endpoints, giving a disconnected two-point limit set.
One can also use a second row constantly equal to the midpoint in the
same system.

For the whole simplex in positive entropy take the product with the full
$q$-shift. Every maximizing law projects to some invariant $\nu$ on the
zero-entropy factor. If $A_m,B_m$ are the two length-$m$ names, then
$\HH(B_m\mid A_m)$ is subadditive by the chain rule and stationarity.
Its rate is $\log q$, hence it equals $m\log q$ for every $m$.
Thus the second process is uniform iid and independent of the first
in every finite window. This identifies the entire maximizing simplex
with $K$ and proves the same selection conclusion for it.

\clearpage
\section{Dense periodic points}\label{dense}
We can preserve the entire selection assertion under an enlargement
in which the original shift need no longer carry every invariant law.

\begin{thm}\label{full}
In Theorem~\ref{main} one can require dense periodic points if one
replaces $\MM(X)=\MM(Y)$ by the conclusion that $\Theta(K)=\MM(Y)$
is a closed face of $\MM(X)$. The new shift has an invariant probability
of full support. In particular Corollary~\ref{negative} holds with dense
periodic points, both at zero entropy and at $\log q$.
\end{thm}

\begin{proof}
\emph{Endpoint accounting.}
We need an explicit bound for the endpoint cost in
Proposition~\ref{count}. In that proposition one may take, for large $n$,
\begin{equation}\label{endpoint}
 C_n=.78c\sqrt n
\end{equation}
after a possible decrease of $\kappa$. Indeed the two exterior intervals
together cost at most $.50c\sqrt n+O(\log n)$ by the short-interval
bound, and the two missing neighbors together cost at most
$.25c\sqrt n$. After transferring charges, all remaining gaps have
nonnegative savings before the ignored errors, including those in the
last incomplete group. The errors of this remainder are $o(\sqrt n)$. To pay the penalty
for the remaining brackets choose $\kappa$ so that
$(B(n)+2)P_n\le .01c\sqrt n$, then take $n$ so large that the errors
are at most $.01c\sqrt n$. This gives \eqref{endpoint}.

Call an original word one over the alphabet of $U=X_j$ satisfying all
the local tests of size at most $n$ from $U$. The counting arguments
above use just these tests. For length at least $n$ such a word also
extends to $U^{[n]}$ by the overlap graph. Shorter words occur in $U$
because the tests include the entire word. For an original word $v$
let $b(v)$ have its earlier meaning. By summing over brackets and statuses,
\begin{equation}\label{tilt}
 \sum_{|v|=l}\exp\big(\delta_n[b(v)+n r(v)]\big)
 \le \exp\big((a_n+\eta_n)l+.79c\sqrt n\big),\qquad
 \eta_n=\log(1+4e^{-P_n/2}).
\end{equation}
Indeed $n\delta_n<P_n/2$, and for $r$ brackets there are at most
$\binom lr 2^{2r+1}$ specifications. The fixed factor two fits in the
extra $.01c\sqrt n$.

\emph{Enlargement.}
Introduce a new letter $\star$. As initial blocks take segments of
finite-island configurations including all their islands, with at least
one tail site on either side, and also arbitrary nonempty words of $Y$.
For $f(s)=\lfloor s^{1/4}\rfloor$ close this family under the two finite
operations
\[
 A\star^s B,\qquad (A\star^s)^k A,\qquad
 k\ge1,\quad s\ge1,\quad |A|,|B|\le f(s)
\]
(with just $A$ needed in the second operation). Take the shift $Z$ whose
language consists of factors of the resulting finite blocks. Every such
block is extendible by taking arbitrarily many repeats at a sufficiently
large spacing, so this language description is exact. In fact periodic
points are dense. Joining two blocks at all sufficiently large spacings
gives mixing. Choose a countable dense set of periodic points and mix their
orbit laws with positive weights summing to one. The resulting invariant
probability has full support.

Extend the letter action by fixing $\star$. Extend each presentation
by treating $\star$ as a barrier like a bracket, mapping it to a single
new symbol still denoted by $\star$. The images of initial blocks are
independent of their surroundings. The tail sites protect the final
position from copying a digit outside, and the opening bracket blocks
any test from inside an island that would read beyond the left end.
Thus the recoded blocks obey the same two operations. Every word without
$\star$ comes from $U$ and every word of $U$ occurs. Write $V$ for
the extended presentation of $Z$. In particular $U^{[n]}\subset V^{[n]}$.

\emph{Short separators.}
Put $M=\lfloor .9n\rfloor$. In a length-$N$ word from $V^{[n]}$ remove
maximal runs of $\star$ of length at least $M$. For each remaining
nonempty interval $I$, of length $l$, there are two possibilities.
If it has no run of stars flanked on both sides by nonstars in $I$, it
is an original word $v$ with possibly fewer than $M$ extra stars at
each end (use $v$ empty for an all-star interval). Set
$D(I)=b(v)+nr(v)$. Otherwise set $D(I)=l$. We claim
\begin{equation}\label{chunk}
 \sum_{|I|=l}\exp(\delta_n D(I))
 \le \exp\big((a_n+\eta_n)l+.82c\sqrt n\big).
\end{equation}
The first case follows from \eqref{tilt} with a polynomial factor for the
ends. In the second case each maximal nonstar segment has length at most
$f(M)$. Indeed it is adjacent to an internal run of $s<M$ stars.
In a true block, the operation creating this run has adjacent children
of length at most $f(s)$, and the children start and end in nonstars.
Any violation is visible in $s+f(s)+2\le n$ positions, including a
nonstar across the run.

In this second case a subword of length at most $n$ has log count
$O(f(M)+\log n)$. To see this, trim exterior stars. With no internal
separator the trimmed length is at most $f(M)$. Otherwise take an actual
witness for the subword and descend its finite construction until the
trimmed word first spans two or more children in one operation. Their
separating run has length $s<M$. In the first operation the two words
of length at most $f(M)$ suffice along with the cut positions. In the
second, a subword of the periodic repetition of $A\star^s$ is determined
by $A,s$, the phase and the length. The trimmed ends cost only polynomial
factors. Splitting $I$ into $\lceil l/n\rceil$ such subwords gives an
upper bound on the log count of
$O((l/n+1)(n^{1/4}+\log n))$. Its slope plus $\delta_n$ is smaller than
$a_n$ for large $n$, proving \eqref{chunk}.

\emph{Control of separators.}
Write $D_*(w)$ for the sum of $D(I)$ plus the number of removed sites.
If there are $k$ removed runs with total length $p$, then $p\ge Mk$.
For fixed positions of the runs, the logarithm of the sum of
$\exp(\delta_n D_*(w))$ over all such words is bounded by
\[
 (a_n+\eta_n)(N-p)+\delta_n p+.82c\sqrt n(k+1)
 \le (a_n+\eta_n)N+.82c\sqrt n-.05c\sqrt n\,k.
\]
This uses $(a_n-\delta_n)M\ge .87c\sqrt n$ for large $n$. There are
at most $\binom{N+1}{2k}$ choices of endpoints. Sum over $k$ and use
the binomial theorem. For $W$ distributed according to the length-$N$
marginal of the Parry law on $V^{[n]}$, the finite relative entropy
inequality gives
\[
 \HH(W)+\delta_n\mathbb E D_*(W)
 \le (a_n+\eta_n)N+.82c\sqrt n+
 (N+1)\log(1+e^{-.025c\sqrt n}).
\]
Since the entropy rate is at least $a_n$, the upper limit of
$\mathbb E D_*(W)/N$ as $N\to\infty$ tends to zero with $n$. Also the
entropy rate tends to zero, proving zero entropy of $Z$.

Outside preferred windows the number of starts is at most
$O(D_*(W)+n(k+1))$. Indeed the second kind of interval and the removed
sites are fully counted, the first kind uses the estimate at the end
of Section~6, and trimming costs $O(n)$ per interval. As $Mk\le D_*(W)$,
the preferred-window probability still tends to one. This proves the
same tracking assertion. The probabilities supported on $Y$ form a
closed face by positivity and closedness of $Y$. Finally products with
a full shift preserve density of periodic points by taking common
multiples of periods.
\end{proof}

\clearpage
\section{Scope and checks}

\head{The same invariant laws, different limits.}
For a concrete comparison take $Y=\{0^{\ZZ},1^{\ZZ}\}$ with the exchange,
and use just two rows. In the first prescribe the mass at $0^{\ZZ}$ at
every order. In the second prescribe the mass at $1^{\ZZ}$ at every order.
Take the finite-row version of Theorem~\ref{main}. The conjugacy from
$X_1$ to $X_2$ has radius at most one in both directions and fixes every
point of $Y$. Thus it fixes every invariant probability under the common
identification. Nevertheless the two Parry limits are mutually singular.
Moreover, for some $\gamma>0$,
\[
 \big|h(X_1^{[n]})-h(X_2^{[n]})\big|
 \le \exp(-\gamma\sqrt n/\log n)
\]
for all large $n$, by \eqref{rare} and the common lower bound.
In the presentation $X$ before the copies are added, the exchange acts
by a letter permutation and preserves every approximating measure by
uniqueness. All limit points are supported on $X$, since every forbidden
cylinder eventually has probability zero. They are therefore supported on
$Y$. Symmetry forces convergence to the midpoint in this presentation.
These three presentations have the same invariant laws, and the two
recodings out of $X$ are identical on the support of every such law.

\head{Quantifiers.}
The compact sets in Corollary~\ref{compact} are specified as a countable
list in advance. The theorem does not supply uncountably many presentations
of a fixed subshift. For each fixed system there are only countably many
finite-alphabet presentations by sliding block codes, up to renaming
letters. In Theorem~\ref{main} a proper subsystem carries all invariant
probabilities. Theorem~\ref{full} allows full support at the cost of
additional invariant measures. Neither gives minimality or a full-support
ergodic limit moved by an automorphism.

\head{Finite diagnostics.}
The companion program \emph{Parry-check.py} checks cyclic cuts against independent adjustment
words in a small model, verifies the effect of the preceding digit copy,
and tests the integer rounding and the transfer of costs. These are
diagnostics only. With a twelve-site period and five adjustment words,
the program checks 38,400 cuts with 2,400 exclusions. It also compares
5,597 adjacent rates numerically. The large-order estimates and the quantifiers over
simplices and arrays use the proofs above.

\noindent AI assistance was used.

\begin{thebibliography}{9}
\small\raggedright
\bibitem{ckp}
V. Cyr, B. Kra and S. Petite,
\emph{Strong approximations of shifts and the characteristic measures problem},
\href{https://arxiv.org/abs/2307.06451v1}{arXiv:2307.06451v1},
Sections 2.2 and 4.4, Question 4.17.
\bibitem{ft}
J. Frisch and O. Tamuz, \emph{Characteristic measures of symbolic
dynamical systems}, Ergodic Theory Dynam. Systems,
\href{https://doi.org/10.1017/etds.2021.16}{doi:10.1017/etds.2021.16}.
\bibitem{stable}
S. Coles, V. Cyr, B. Kra and R. Pavlov, \emph{Stable covers of subshifts},
\href{https://arxiv.org/abs/2602.04097v1}{arXiv:2602.04097v1}.
\bibitem{cd}
P. Cecchi Bernales and S. Donoso, \emph{Strong orbit equivalence and
superlinear complexity},
\href{https://arxiv.org/abs/2009.13654v2}{arXiv:2009.13654v2}.
\end{thebibliography}
\end{document}